\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[mathscr]{eucal}
\usepackage[a4paper,textwidth=148mm,textheight=231mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{125267}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Hom}{\operatorname{Hom}}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}

\newcommand{\End}{\operatorname{End}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\id}{\mathrm{id}}

\newcommand{\f}{\mathbb F_\ell}
\newcommand{\Sel}{\operatorname{Sel}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\inv}{\operatorname{inv}}
\newcommand{\cD}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\sha}{\mathop{\mathrm{Sha}}}

\newcommand{\SymD}{\operatorname{Sym}_{\cD}}
\newcommand{\AltD}{\operatorname{Alt}_{\cD}}
\newcommand{\cX}{\mathcal X}
\newcommand{\cF}{\mathcal F}
\newcommand{\cS}{\mathcal S}

\hypersetup{pdftitle={Selmer Growth without New Points in Cyclic Prime-Power Extensions},pdfauthor={Ziqian Wang}}
\title[Selmer growth without new points]{Selmer Growth without New Points\\ in Cyclic Prime-Power Extensions}
\author{Ziqian Wang}
\date{}
\begin{document}
\begin{abstract}
Let $E$ be an elliptic curve over the rationals of rank
at least two. For every sufficiently large prime $\ell$ and
every $a\ge1$, we construct cyclic extensions of degree $\ell^a$
in which $E$ gains no points but the reduced Tate--Shafarevich
group acquires two cyclic summands of order $\ell^a$.
More generally, we determine the joint distribution of two
lifting obstructions on the mod $\ell$ Selmer group of any
abelian variety over the rationals, for sufficiently large
$\ell$. In a family of cyclic extensions of degree $\ell^a$
defined by local conditions and ordered by conductor,
the first form is asymptotically uniform among symmetric forms
compatible with the endomorphisms. Conditional on this form,
the second is uniform among compatible alternating forms on
its radical. Their nullities count Selmer blocks of lengths
at least two and at least three in every nontrivial layer.
When the second radical vanishes, we compute the elementary
divisors of the primary Tate--Shafarevich groups modulo
divisibility. For any finite list of abelian varieties over
number fields, every sufficiently large $\ell$, every $a\ge1$
and each fixed $r\ge2$, a positive lower proportion of all
tame cyclic fields of degree $\ell^a$ with exactly $r$ ramified
primes preserve all the point groups simultaneously.
No finiteness of Tate--Shafarevich groups is assumed.
\end{abstract}
\maketitle

\section{Introduction}

How often can a cyclic extension leave every rational point
group in a given list unchanged, and what can happen to the
Selmer groups in the same extension? Even when there are no
new points the primary Tate--Shafarevich group may grow.
We study both questions by computing two successive obstructions
to lifting residual Selmer classes. The distribution of the
second obstruction matters even for determining the growth
of the first layer.

\begin{thm}[Simultaneous stability]\label{main}
Let $A_i/K_i$ be a finite list of abelian varieties over number
fields. For every sufficiently large prime $\ell$, every $a\ge1$,
every finite set of rational places $\Sigma$ and every number
field $D$, there are infinitely many cyclic extensions $L/\Q$
of degree $\ell^a$, split at $\Sigma$ and linearly disjoint
from $DK_1\cdots K_t$, for which
\[
                     A_i(K_iL)=A_i(K_i)\qquad(1\le i\le t).
\]
They can be taken successively linearly disjoint, each totally
and tamely ramified at exactly two primes and unramified elsewhere.
More generally, for each fixed $r\ge2$, let $N_r(X)$ count
such fields of conductor at most $X$ with exactly $r$
ramified primes, all totally and tamely ramified. Then
\[
                 N_r(X)\asymp_{A_i/K_i,\,\ell,a,\Sigma,D,r}
                 X(\log\log X)^{r-1}/\log X .
\]
In this count disjointness
is required from the prescribed compositum only.
\end{thm}

For example, if the list consists of elliptic curves over $\Q$
of rank at least two, one may in addition prescribe two new
cyclic summands in the reduced primary group of each curve in
every layer (Corollary~\ref{twonew}).
The threshold for $\ell$ depends only on the original list.
The estimate is of the full order for tame cyclic fields with
$r$ fixed. We give a second count below in which the number
of ramified primes is unrestricted.

\subsection{A distribution law}
Put $A=\prod_i\Res_{K_i/\Q} A_i$. The point groups in the
theorem are the factors of $A(L)$ by disjointness.
The following results concern any nonzero abelian variety
$A/\Q$. One may omit zero factors and add an elliptic curve
if the list is empty. Write $G_k$ for the absolute Galois group of a field $k$.
Fix a rational polarization and write
\[
   V=A[\ell],\qquad S=\Sel_\ell(A/\Q),\qquad
   \cD=\End_\Q(A)\otimes\f,\qquad d_A=\dim_\Q\End^0_\Q(A).
\]
Here $\f$ is the field of $\ell$ elements. We use all of $S$,
including classes which need not be represented by points.
A form $b$ on a $\cD$-module is \emph{balanced} if
$b(dx,y)=b(x,d^*y)$ for the Rosati involution $*$.
Write $\SymD(M)$ and $\AltD(M)$ for the spaces of balanced
$\f$-valued symmetric and alternating forms on $M$.

Fix a finite set $B$ containing infinity, $\ell$ and the bad
primes of $A$. Call a prime $q\notin B$ admissible if
\[
           q\equiv1\bmod\ell,\qquad A(\F_q)[\ell]=0 .
\]
Write $\cF_a(X)$ for the cyclic fields of degree $\ell^a$
and conductor at most $X$ split at $B$ and ramified only at
admissible primes. Inertia need not have full order at every
ramified prime. Fix $A,\ell,a,B$ before letting $X$ tend to
infinity. Write $\Gamma$ for the image on $V$, $\Gamma_1$
for the kernel of its multiplier, and
\[
       \theta_\ell=
        \frac{|\{g\in\Gamma_1:\det(g-1)\ne0\}|}{|\Gamma_1|}.
\]

\begin{thm}[Two successive forms]\label{law}
For all sufficiently large $\ell$ and all $a\ge1$,
\[
          |\cF_a(X)|\sim c_{A,\ell,a,B}\,
                     X(\log X)^{a\theta_\ell-1},
                    \qquad c_{A,\ell,a,B}>0.
\]
Choose $L$ uniformly in this family and an isomorphism
$\Gal(L/\Q)\simeq\Z/\ell^a\Z$ uniformly. Let $\chi$ be the
resulting character reduced modulo $\ell$. The two forms
$P_\chi,Q_\chi$ constructed in Section~\ref{sec:forms} satisfy
\begin{equation}\label{jointlaw}
 \lim_{X\to\infty}\Pr(P_\chi=b,\ Q_\chi=c)
 =\frac{1}{|\SymD(S)|\,|\AltD(\rad b)|}
\end{equation}
for every $b\in\SymD(S)$ and $c\in\AltD(\rad b)$.

For every nontrivial layer $F$ of $L/\Q$, let $n_j(F)$ be the
number of Jordan blocks of size at least $j$ of a generator
of $\Gal(F/\Q)$ acting on $\Sel_\ell(A/F)$. Simultaneously
in all these layers one has
\begin{equation}\label{blocks}
  n_1(F)=\dim S,\qquad n_2(F)=\dim\rad P_\chi,\qquad
  n_3(F)=\dim\rad Q_\chi.
\end{equation}
Thus the joint law of the three block counts is intrinsic
to the fields.
\end{thm}

Changing the marking by a unit with reduction $u$ multiplies
the first and second forms by $u$ and $u^2$, respectively.
The formula concerns a
family with a restriction at \emph{every} ramified prime.
Its exponent $a\theta_\ell-1$ reflects that restriction.
We make no positive-proportion assertion in the family of
all cyclic fields with unrestricted ramification.

\begin{thm}[Stable strata]\label{strata}
In $\cF_a(X)$ the limiting proportion for which no layer has a
block of length three or more is
\[
   \frac{1}{|\SymD(S)|}\sum_{b\in\SymD(S)}
   \frac{|\{c\in\AltD(\rad b):\rad c=0\}|}
        {|\AltD(\rad b)|}
     \ \ge\ 1-\frac{2d_A}{\ell-1}.
\]
Every such field has $A(L)=A(\Q)$. Write $C_F$ for
$\sha(A/F)[\ell^\infty]$ modulo its maximal divisible subgroup.
If $C_\Q\simeq\bigoplus_{i=1}^d\Z/\ell^{e_i}\Z$ with $e_i\ge1$,
then on this event, with $h=\dim\rad P_\chi$, one has
\begin{equation}\label{introformula}
       C_F\simeq\bigoplus_{i=1}^d\Z/\ell^{e_i+j}\Z
                    \ \oplus\ (\Z/\ell^j\Z)^h
          \qquad([F:\Q]=\ell^j,\ 1\le j\le a).
\end{equation}
The divisible parts of the primary groups agree by restriction.
\end{thm}

The displayed probability is for a sufficient Selmer condition.
It need not equal the probability of point stability alone.
For example, take an elliptic curve over $\Q$ and write
$s=\dim S$. Then $\cD=\f$. For every even $h$ with $0\le h\le s$,
the stratum with this $h$ and $\rad Q_\chi=0$ has positive
limiting proportion. Indeed a symmetric matrix of nullity $h$
and a nonsingular alternating matrix of size $h$ exist.
In particular for an elliptic curve of rank at least two,
one can preserve the point group and obtain two new cyclic
summands of order $\ell^j$ in \eqref{introformula} in every
layer, without any information about $C_\Q$.

For instance, if $s=2$, the proportion in Theorem~\ref{strata}
is exactly
\[
                    1-\ell^{-1}+(\ell-1)\ell^{-4}.
\]
Of the $\ell^3$ symmetric matrices, $\ell^2$ are singular.
Indeed the equation $xz=y^2$ has $\ell(\ell-1)$ solutions
with $x\ne0$ and $\ell$ with $x=0$. A rank-one matrix leaves
a line on which the second form is necessarily zero. Only
the zero matrix can contribute the last term, since on the
full plane $\ell-1$ of the $\ell$ alternating forms are perfect.

\subsection{Relation to earlier work}
Mazur and Rubin, with an appendix by Larsen
\cite[Theorem~1.2, Remarks~1.4 and~10.4, Theorem~11.2]{MR},
prove Diophantine stability for a positive-density set of
primes under simplicity and endomorphism hypotheses, discuss
their removal and give a quantitative bound in prime degree.
Ray \cite[Theorems~A and~B]{Ray} studies stability of points
and Tate--Shafarevich groups for non-CM elliptic curves of
rank zero. See also Fischer and Nordentoft \cite{FN} for
analytic nonvanishing, Keliher and Park \cite{KP} for Selmer
rank distributions, and Graham \cite{Gra} for fixed parts in
cyclic extensions.

Two preprints are particularly close to the present work.
For elliptic curves over $\Q$ under local and residual-image
conditions, Shaibat \cite[Theorems~1 and~3]{Sh} studies the
symmetric form on the full residual Selmer group at one
auxiliary prime, its distribution, stability without assuming
finiteness of $\sha$, and the elementary divisors in the
case of a nonsingular first form. OpenAI
\cite[Section~1.6 and Theorem~14.1]{ET} asserts simultaneous
stability for arbitrary finite lists in maximal $\ell$-power
subfields of prime cyclotomic fields, together with analytic
nonvanishing and primary $\sha$ vanishing, using recent
finiteness results. The use of commutators to vary the first
pairing has these precedents. We use neither preprint as a
theorem. We do not address analytic nonvanishing.

For a rank-two calculation with tame pairings on congruent
number curves see Jaswal \cite{Jas}. OpenAI
\cite[Proposition~15.1]{ET} also relates the first corank to
Selmer lengths in prime degree. Simultaneous control has
been studied for quadratic twists. Tong \cite{Tong} describes
relations among first Cassels--Tate pairings, and van Rijn
\cite{Rijn} prescribes two-primary groups for several rank-zero
twists of a particular elliptic curve by varying one prime.
We keep the abelian varieties fixed and change the field by
odd prime-power cyclic extensions. The conditional law
\eqref{jointlaw} concerns the next pairing even when the
first is singular.

Successive radicals and changes of symmetry occur in the
theory of derived heights, for example in Howard \cite[Section~2]{Ho}.
For higher Selmer statistics in grids of twists see Smith
\cite[Theorems~4.18 and~6.2]{Sm}. Here the group being filtered
is the residual Selmer group over a varying field, with a fixed
ground-field Selmer space. The restriction on ramification is
related to the counting problem of Mazur and Rubin
\cite[Section~11]{MR} and to the conductor conditions of
Tavernier \cite{Ta}.

The second obstruction is needed when the first form has
a radical. In some endomorphism types every balanced
symmetric form is singular. We construct an alternating
form on its radical and compute its conditional distribution.
The proof uses a square-zero extension in each of two
character directions. Interchanging them gives the symmetry
of a mixed pairing, by naturality of the finite-module
Cassels--Tate pairing of Morgan and Smith \cite{MS}.
We then prescribe arbitrarily large matrices of mixed
coefficients by Frobenius. This permits Fourier cancellation
even after fixing the conductor and the first form, for
a set of conductors of asymptotically full weight.
For a fixed number of ramified primes a separate argument
uses just two directions and an effective prime count.

\section{Residual modules}

Discard a finite set of primes including $2,3$ and those
dividing the degree of the chosen polarization. Write
$\Gamma$ for the image on $V$,
$\cD=\End_\Q(A)\otimes\f$, and $e:V\times V\to\f(1)$
for the perfect alternating pairing. The Rosati involution
$*$ is defined on $\cD$ for these primes. A bilinear form
$b$ is called balanced if $b(dx,y)=b(x,d^*y)$.

\begin{lem}\label{image}
For all sufficiently large $\ell$ the $\Gamma$-module $V$
is semisimple with commutant $\cD$. The group $\Gamma$
contains a nonidentity scalar and an element $w$ of order
prime to $\ell$ with multiplier one and no eigenvalue one.
\end{lem}
\begin{proof}
The semisimplicity and commutant statements are the
Masser--W\"ustholz theorem in \cite[Theorem~2.4]{Zy}.
By Zywina \cite[Lemma~2.7(ii)]{Zy}, fix a good rational
prime $p$ splitting in the connected monodromy field and outside the exceptional set of density zero, such that the eigenvalues of arithmetic Frobenius
on the covariant Tate module generate a torsion-free group
of maximal rank. By \cite[Theorem~1.2(a)]{Zy} the index
of the $\ell$-adic image in the integral points of its
algebraic monodromy group is bounded for all sufficiently
large $\ell$. Fix $b$ equal to the factorial of an integral
upper bound. We also exclude the prime divisors of $b$.
The Zariski closure of the powers of this
semisimple Frobenius contains the scalar torus. Indeed
in diagonal coordinates a multiplicative relation between
the eigenvalues has exponent sum zero by purity. Thus the
integral points contain all unit scalars. The image contains
their $b$-th powers by the permutation action on cosets.
In particular its reduction contains a nonidentity scalar.

No Frobenius eigenvalue $\alpha$ has $\alpha^2/p$ a root
of unity. In fact $p$ belongs to the eigenvalue group by
polarization. Torsion-freeness would force $\alpha^2=p$,
and rationality would then give both square roots as
eigenvalues, putting $-1$ in that group. Hence
$p^{-b}\operatorname{Frob}_p^{2b}$ acts with multiplier
one and no fixed vectors after reduction at all sufficiently
large $\ell$: the finitely many nonzero algebraic numbers
$(\alpha^2/p)^b-1$ exclude only finitely many primes.
Raise the reduction to a sufficiently large $\ell$-power
to obtain $w$ without introducing a fixed vector.
\end{proof}

\begin{lem}\label{balance}
There is a balanced symmetric form on $S$ whose radical
$U$ is a direct sum of mutually nonisomorphic simple
$\cD$-modules, each admitting a perfect balanced alternating
form. The number of these constituents is bounded by
$\dim_\Q\End^0_\Q A$, independently of $\ell$.
\end{lem}
\begin{proof}
The finite algebra $\cD$ is semisimple by Lemma~\ref{image}.
First we show that $S$ and its contragredient for $*$ have
the same multiplicities. For an idempotent $a\in\cD$
consider $aV$ with the projected Kummer conditions.
Its Tate dual is $a^*V$ with the corresponding conditions,
by local Tate duality and the adjoint relation. Their
global invariants vanish by the scalar in Lemma~\ref{image}.
The Greenberg--Wiles formula \cite[Theorem~1.8]{GW} gives
\[
 \dim aS-\dim a^*S=
 \sum_v\big(\dim a\mathcal L_v-\dim(aV)^{G_{\Q_v}}\big),
\]
where $\mathcal L_v$ is the local Kummer image. All
unqualified dimensions in finite modules are over $\f$.

Lift $a$ to an idempotent in $\End_\Q(A)\otimes\Z_\ell$
by completeness. At a finite place the summand in this
sum is the free $\Z_\ell$-rank of its image on the
pro-$\ell$ completion of $A(\Q_v)$. Indeed the torsion
parts contribute equally to the quotient modulo $\ell$
and to the kernel of $\ell$. This rank is zero away
from $\ell$ and at $\ell$ equals the rank of the
idempotent on $\Lie(A)\otimes\Q_\ell$ by local
uniformization. At infinity the summand is minus its rank
on the positive Betti space, by comparison and
$\ell\ne2$. These ranks agree. Real uniformization
identifies the positive Betti space over $\R$ with
the real Lie algebra, equivariantly for rational
endomorphisms. In particular their rational trace
functionals agree, hence also on the lifted idempotent.
The sum is zero. Taking primitive idempotents proves the
multiplicity assertion.

For clarity, duality here is the $\f$-linear dual with
action through $*$. Pair distinct dual simples with equal
multiplicities by the symmetric evaluation form. On a
self-dual simple choose a balanced isomorphism to its dual,
and take its symmetric and alternating parts. Each
nonzero part is perfect by simplicity. If a symmetric
one exists, use it on every copy. Otherwise pair copies
in twos by the symmetric evaluation form and leave just
one radical copy for an odd multiplicity. This copy
admits a perfect balanced alternating form. There is at
most one per simple type, as claimed.
\end{proof}

\begin{lem}\label{span}
Let $M$ be any finite $\cD$-module. The forms
\[
          e(fx,gy)\ \pm\ e(fy,gx),
             \qquad f,g\in\Hom_{\cD}(M,V)
\]
span all balanced symmetric forms for the plus sign and
all balanced alternating forms for the minus sign, after
choosing a generator of $\f(1)$.
\end{lem}
\begin{proof}
The faithful module $V$ contains every simple type.
Choose a split embedding $j:M\to V^b$ with retraction
$u$. For a desired form $B$ define $l$ by
$e^{\oplus b}(v,ly)=B(uv,y)$. Balance makes $l$
$\cD$-linear. Use the components of $j,l$ and divide
the symmetrization or antisymmetrization by two.
\end{proof}

\section{Two lifting obstructions}\label{sec:forms}
Let $G=G_\Q$ and use continuous inhomogeneous cochains.
Let $\cX$ be the $\f$-space of additive characters of $G$
split at $B$ and unramified outside the admissible primes.
Each character has finite ramification. For an admissible prime $q$,
\begin{equation}\label{localzero}
           H^j(\Q_q,V)=0\qquad (j=0,1,2)
\end{equation}
by the Frobenius condition, self-duality and the local Euler
characteristic formula. The same holds for successive extensions
of copies of $V$. It also holds over local extensions of
$\ell$-power degree, since raising Frobenius to an $\ell$-power
cannot give a new eigenvalue one.

For $\alpha\in\cX$ let $M_\alpha=V+\eps V$ with $\eps^2=0$
and action $(1+\eps\alpha(g))g$. For a module $W$ used below
put $W_\beta=W+\delta W$, $\delta^2=0$, with the analogous
additional twist by $\beta$. All these modules carry
the following local conditions. At $B$ take the Kummer
condition in each coefficient, at admissible primes use
\eqref{localzero}, and elsewhere take unramified classes.
Write $\cS(W)$ for the resulting Selmer group. Thus
$\cS(V)=S$. For $W=V$ or $M_\alpha$ use respectively
$e$ or the symmetric pairing
\begin{equation}\label{pair2}
 E_\alpha(v+\eps v',w+\eps w')=e(v',w)-e(v,w').
\end{equation}
The two extra terms from the twist cancel. Both pairings
are perfect, balanced and equivariant with values in $\f(1)$.
The local conditions are self-annihilating by local Tate
duality at $B$, by vanishing at admissible primes and by
unramified duality elsewhere.

\subsection{The pairing in one direction}
Write $E$ for either pairing, of symmetry sign $\eta$,
and $j(y)=E(-,y)$. Define
\[
 b_W(\beta)(x,y)=
 \operatorname{CT}_{\mathcal E_\beta(W)}(x,jy),\qquad
 \mathcal E_\beta(W):\
 0\longrightarrow W\xrightarrow{\delta} W_\beta
        \longrightarrow W\longrightarrow0,
\]
where $\operatorname{CT}$ denotes the pairing of
\cite[Definition~3.2]{MS}. Identify its values in
$\tfrac1\ell\Z/\Z$ with $\f$. The sequence is exact with
local conditions. At $B$ it splits, at admissible primes
all local groups vanish, and elsewhere Frobenius values
lift for unramified classes. Moreover unramifiedness is
detected on a submodule by restriction to inertia, which
acts trivially. These checks apply also to the coefficient
sequences and maps used below.

\begin{lem}\label{first}
The form $b_W(\beta)$ on $\cS(W)$ is balanced, has symmetry
sign $-\eta$, and depends linearly on $\beta$. Its radical
is the image of $\cS(W_\beta)$.
\end{lem}
\begin{proof}
The kernel assertion is \cite[Theorem~1.3]{MS}. Naturality
under endomorphisms gives balance. To check the sign,
identify the middle module with its dual by the form
$E(v',w)-E(v,w')$ in the two $\delta$-coordinates.
This gives a map of the exact sequence to its dual inducing
$-j$ on the submodule and $j$ on the quotient. The duality
and naturality identities of \cite[Theorem~1.3]{MS} give
$b_W(\beta)(x,y)=-\eta b_W(\beta)(y,x)$, since the
transpose of $j$ is $\eta j$.

Here is the cochain formula, including linearity. For
cocycle representatives $x,y$ choose a continuous
one-cochain $H$ in $\f(1)$ with
\begin{equation}\label{primitive}
                       dH=E(x\cup y).
\end{equation}
This is possible by local isotropy and the local-global
injection for the Brauer group. For local lifts $x+\delta u_v$
the pairing is
\begin{equation}\label{ct}
       \sum_v\inv_v\big(-E(u_v\cup y)+\beta\cup H\big).
\end{equation}
Indeed the global cochain lift with second coordinate zero
has differential $\delta(\beta\cup x)$, and a primitive of
the three-cocycle obtained by pairing with $y$ is
$-\beta\cup H$. This gives \eqref{ct} by the cited definition.
Adding two choices of $u_v$ gives an allowed second coordinate
for the sum of two directions, since $du_v=-\beta\cup x$.
At $B$ one can use zero, at admissible primes there is
no restriction and elsewhere one can use unramified lifts.
This proves linearity, including scalar multiplication.
\end{proof}

\subsection{The mixed form}
Put $P_\alpha=b_V(\alpha)$ and $U_\alpha=\rad P_\alpha$.
By Lemma~\ref{first}, $\cS(M_\alpha)$ maps onto $U_\alpha$
with kernel $\eps S$, using the absence of invariants of $V$.
For any $\cD$-submodule $I\subset S$ define
\[
               \cX_I=\{\alpha\in\cX:I\subseteq U_\alpha\}.
\]
We require $P_\alpha(I,S)=0$. Isotropy of $I$ alone would
not suffice. For $\alpha,\beta\in\cX_I$, lift $s,t\in I$ to
$\hat s,\hat t\in\cS(M_\alpha)$ and set
\begin{equation}\label{mixedvalue}
       C_I(\alpha,\beta)(s,t)=
                   b_{M_\alpha}(\beta)(\hat s,\hat t).
\end{equation}

\begin{prop}\label{polar}
The mixed form is well defined and gives a symmetric bilinear
map in the two directions
\[
         C_I:\cX_I\times\cX_I\longrightarrow\AltD(I).
\]
It commutes with restriction to smaller $I$.
\end{prop}
\begin{proof}
Naturality for $v\mapsto\eps v$ gives
$b_{M_\alpha}(\beta)(\eps z,\hat t)=P_\beta(z,t)=0$,
since $E_\alpha(\eps v,\hat w)=e(v,w)$. Alternation gives
the same independence in the second entry. Balance and
linearity in $\beta$ follow from Lemma~\ref{first}.

To interchange the directions, use
\[
   R=V\otimes_{\f} \f[\eps,\delta]/(\eps^2,\delta^2)
\]
with action $(1+\eps\alpha(g))(1+\delta\beta(g))g$.
The sequence
\[
   0\longrightarrow V\xrightarrow{\eps\delta}R
      \longrightarrow R/(\eps\delta V)\longrightarrow0
\]
maps both to $\mathcal E_\beta(M_\alpha)$ and to
$\mathcal E_\alpha(M_\beta)$, with the identity on $R$,
and inclusions by $\eps$ and $\delta$ on the left.
On the right use reduction modulo $\delta$ and $\eps$,
respectively. Representatives of two lifts of $s$ may be
taken with the same constant cocycle $x$, by adjusting
a coboundary. Then $x+\eps u_\alpha+\delta u_\beta$
is a common Selmer class in the quotient, since the two
first-order equations there are independent. In both
diagrams the dual of the left map takes the chosen lift
of $t$, viewed as a functional, to $e(-,t)$. Naturality
therefore identifies both orders of \eqref{mixedvalue}
with the same pairing on the displayed sequence.
This proves symmetry in the directions and hence bilinearity.
Restriction follows from independence of the lifts.
\end{proof}

For $I\subseteq U_\chi$ put $Q_{\chi,I}=C_I(\chi,\chi)/2$,
and write $Q_\chi=Q_{\chi,U_\chi}$. In particular for
$\alpha,\beta\in\cX_I$,
\begin{equation}\label{poly}
 Q_{\alpha+t\beta,I}=Q_{\alpha,I}
             +tC_I(\alpha,\beta)+t^2Q_{\beta,I}.
\end{equation}

\begin{prop}\label{third}
The image in $S$ of the Selmer group for the length-three
module $V[T]/T^3$ with action $\exp(T\chi(g))g$ is
$\rad Q_\chi$.
\end{prop}
\begin{proof}
For $s\in U_\chi$ a lift $\hat s\in\cS(M_\chi)$ pairs
trivially with $\eps S$ under $b_{M_\chi}(\chi)$ by
the first computation in Proposition~\ref{polar}. Thus
$s\in\rad Q_\chi$ if and only if $\hat s$ annihilates
all of $\cS(M_\chi)$, equivalently if $\hat s$ lifts to
the mixed module $R$ with $\alpha=\beta=\chi$.
Such a lift can be averaged with its image under interchange
of $\eps$ and $\delta$ without changing $s$. The invariant
summand is the length-three module under $T\mapsto\eps+\delta$,
since $T^2$ maps to $2\eps\delta$. The inclusion and averaging
respect all the local conditions. Conversely any length-three
lift maps into this mixed module. This proves the assertion.
\end{proof}

\section{From lifts to points and Selmer groups}\label{sec:descent}

We first prove the deterministic part of Theorem~\ref{law}.
Suppose $L$ belongs to $\cF_a(X)$, with defining character
$\widetilde\chi$ reducing to $\chi$. For a nontrivial layer
$F$ put $m=[F:\Q]$, $P=\Gal(F/\Q)$, and take the generator
$\sigma$ corresponding to $1$ modulo $m$. Write $u=\sigma-1$.
Then $\f[P]=\f[u]/u^m$.

\begin{prop}\label{shapiro}
The block counts satisfy \eqref{blocks} for every such $F$.
\end{prop}
\begin{proof}
By Shapiro we can view the Selmer group over $F$ inside
$H^1(\Q,V\otimes_{\f}\f[P])$. We use the regular action on
the second factor. The commuting action corresponds to
multiplication by $\sigma$ or its inverse, which gives the
same filtration. At $B$ the local conditions are the original
Kummer spaces tensored with the group algebra, by splitting.
At admissible primes local cohomology vanishes. Elsewhere
both levels have the unramified condition, which corresponds
under local Shapiro: restricting to inertia gives the direct
sum of the restrictions at the places above the given prime.

For $1\le j\le3$, the kernel of $u^j$ on cohomology is
the image of the cohomology of $V\otimes_{\f} u^{m-j}\f[P]$,
and the latter maps injectively. Indeed all successive pieces
of the filtration are $V$ and hence all consecutive
subquotients have zero invariants. Apply this first to the
inclusion of the image of $u^j$ and then to its kernel
sequence. The local conditions pull back exactly, by splitting
at $B$, \eqref{localzero} and injectivity on inertia cohomology
elsewhere. Thus the same description holds for Selmer groups.

Identify the last $j$ powers with the regular quotient of
length $j$ by multiplication by $u^{m-j}$. In that quotient
put $T=\log(1+u)=u-u^2/2$. The action on the variable factor
is $\exp(T\chi)$, since $j\le3<\ell$. Multiplication by
$u^{j-1}$ on the last $j$ powers is reduction to the constant
coefficient followed by inclusion via the norm line.
The latter inclusion is restriction on Selmer groups.
The image dimension is exactly the number of blocks of
length at least $j$. Now use Lemma~\ref{first} for $j=2$
and Proposition~\ref{third} for $j=3$.
\end{proof}

\begin{thm}\label{growth}
Suppose $Q_\chi$ is nonsingular on $U_\chi$, allowing the zero
space. Then $A(L)=A(\Q)$. For every nontrivial layer $F$,
restriction identifies $S$ with the invariants and
\[
 \Sel_\ell(A/F)/\res S\simeq U_\chi,\qquad
 \sha(A/F)[\ell]/\res\sha(A/\Q)[\ell]\simeq U_\chi
\]
as $\cD$-modules.
\end{thm}
\begin{proof}
Proposition~\ref{shapiro} excludes blocks of length three
or more. On the resulting length-two filtration, multiplication
by $u$ identifies the quotient by invariants with the image
of the first lift space in $S$, which is $U_\chi$.

There is no $\ell$-torsion in $A(L)$: otherwise a nonzero
space $V^{G_L}$ would contain a nonzero invariant for the
$\ell$-group $\Gal(L/\Q)$, contrary to Lemma~\ref{image}.
The Mordell--Weil lattice tensored with $\Z_\ell$ therefore
injects after reduction into the Selmer group. If the rank
grew, the rational representation would have a primitive
$\ell^k$-th eigenvalue $\zeta$ for some $k>0$. The square
of $\sigma-1$ maps the lattice into $\ell$ times itself
by the block bound, whereas
$v_\ell((\zeta-1)^2)=2/\varphi(\ell^k)<1$ for $\ell\ge5$.

The character $\widetilde\chi$ is a sum of prime-conductor
characters by Kronecker--Weber and tameness. At least one
has order $\ell^a$, so $L$ is totally ramified at some
good prime $q$ with $\ell^a\mid(q-1)$. As $\ell$ is odd,
$q-1>\ell^a$. Every conjugate difference of a point is
torsion by the rank equality, and reduces to zero at $q$.
The formal logarithm is injective on this kernel: in the
normalization $v(q)=1$, all its parameters have valuation
at least $1/\ell^a>1/(q-1)$. Thus the differences vanish.
The two Kummer sequences now give the assertion on $\sha[\ell]$
and injectivity of restriction on that group.
\end{proof}

\section{Elementary divisors in the tower}
\label{sec:primary}

Write $H_E=\Sel_{\ell^\infty}(A/E)$ for the direct limit of the
Kummer Selmer groups, for each $\Q\subseteq E\subseteq L$. For an
abelian group $H$ let $H_{\rm div}$ be its maximal divisible subgroup.
Put
\[
 C_E=\sha(A/E)[\ell^\infty]\big/
                    \big(\sha(A/E)[\ell^\infty]\big)_{\rm div}.
\]
This group is finite without any finiteness assumption on $\sha$.

\begin{thm}\label{primary}
Take the fields of Theorem~\ref{growth}. The maximal divisible subgroups of
$\sha(A/E)[\ell^\infty]$ are identified by restriction throughout
the tower. For $\Q\subseteq E\subseteq F\subseteq L$ with
$[F:E]=\ell^b$, restriction on $C_E$ is injective, $\res_{F/E}\operatorname{cor}_{F/E}$
acts on $C_F$ as multiplication by $\ell^b$, and
\begin{equation}\label{primarytransfer}
 \res_{F/E} C_E=\ell^b C_F,\qquad
 \operatorname{cor}_{F/E}: C_F/C_F[\ell^b]\xrightarrow{\ \sim\ } C_E .
\end{equation}
Suppose $C_{\Q}\simeq\bigoplus_{i=1}^d\Z/\ell^{e_i}\Z$,
where $e_i\ge1$, and put $U=U_\chi$ and $h=\dim_{\f}U$. For
$[F:\Q]=\ell^j$ with $1\le j\le a$, as abelian groups one has
\begin{equation}\label{primaryformula}
 C_F\simeq
 \bigoplus_{i=1}^{d}\Z/\ell^{e_i+j}\Z
        \ \oplus\ (\Z/\ell^{j}\Z)^h,\qquad
 |C_F|=|C_\Q|[F:\Q]^{d+h}.
\end{equation}
\end{thm}

\begin{proof}
\emph{Descent before passage to the reduced group.}
Since $A(L)[\ell]=0$, the natural map
$H^1(E,A[\ell^n])\to H^1(E,A[\ell^\infty])$ identifies its source
with the $\ell^n$-torsion of the target. The Kummer condition at a
place is the kernel of the map to local $H^1$ with coefficients in
$A$. Consequently $H_E[\ell^n]=\Sel_{\ell^n}(A/E)$.
Finiteness for $n=1$ implies that the Pontryagin dual of $H_E$
is finitely generated over $\Z_\ell$, by compact Nakayama. By the
Kummer sequence
\[
  0\longrightarrow A(E)\otimes(\Q_\ell/\Z_\ell)
    \longrightarrow H_E\longrightarrow\sha(A/E)[\ell^\infty]
    \longrightarrow0 ,
\]
whose first term is divisible and thus a direct summand as an
abelian group, we have $C_E=H_E/(H_E)_{\rm div}$ canonically.

For $P=\Gal(F/\Q)$ we claim
\[
                        \res H_{\Q}=H_F^P
\]
with injective restriction. Indeed at level $\ell^n$ this holds for
global cohomology by inflation--restriction, since $A(F)[\ell^n]=0$.
At $B$ the primes split. At each conductor prime downstairs,
$H^1(\Q_q,A[\ell^n])=0$ by \eqref{localzero} and the filtration by
copies of $V$. Elsewhere the Kummer condition is unramified and
inertia is unchanged. This proves descent of the local conditions,
and restriction always preserves them. Taking the union proves the
claim. The same proof applies to any pair of layers $E\subset F$,
using the local observation following \eqref{localzero} for
primes whose inertia has smaller order than the full degree.
Performing this step on the full Selmer group avoids any
assumption that invariants commute with taking its Kummer quotient.

Write $J_E=(H_E)_{\rm div}$. On $T_\ell J_F$ the action of $P$
reduces modulo $\ell$ to the action on $J_F[\ell]\subset H_F[\ell]$.
By Theorem~\ref{growth} the square of the augmentation ideal kills
this reduction. Thus $P$ acts trivially on the Tate module. Otherwise
a primitive $\ell^k$-th eigenvalue $\zeta$, $k>0$, would have
$v_\ell((\zeta-1)^2)=2/\varphi(\ell^k)<1$, although for a generator
$\sigma$ the operator $(\sigma-1)^2$ maps the lattice into $\ell$ times itself. Hence $P$ also acts
trivially on $J_F$. By descent and divisibility
$J_F=\res J_{\Q}=\res J_E$. The Kummer terms agree by point stability,
proving the assertion on divisible subgroups of $\sha$.
It follows that restriction is injective on the $C_E$ for all
intermediate layers. Moreover $J_F$ is divisible, so passage to
$\ell$-torsion in $0\to J_F\to H_F\to C_F\to0$ is exact. Thus
\begin{equation}\label{primaryrank}
 \dim_{\f} C_F[\ell]=d+h \qquad(F\ne\Q)
\end{equation}
and $(\sigma-1)^2 C_F[\ell]=0$ for $\sigma\in P$.

\emph{Duality and transfer.}
For clarity, the required perfect pairings and adjointness can all
be obtained at finite level. Fix $n$ so large that $\ell^n$ kills
every $C_E$ in the finite tower. Use the Kummer local conditions on
\[
   0\longrightarrow A[\ell^n]\longrightarrow A[\ell^{2n}]
        \xrightarrow{\ell^n}A[\ell^n]\longrightarrow0 .
\]
By \cite[Theorem~1.3 and Example~1.4]{MS}, identifying the dual
groups by our polarization of degree prime to $\ell$, both kernels
of the associated pairing are
$\ell^n H_E[\ell^{2n}]=J_E[\ell^n]$. Indeed the quotient map
and the dual of the inclusion both induce multiplication by
$\ell^n$ under the compatible Weil pairings. The equality
follows from divisibility and $\ell^n C_E=0$. Thus the pairing descends
to a perfect pairing on $C_E=H_E[\ell^n]/J_E[\ell^n]$. These
pairings are Galois invariant and restriction is adjoint to
corestriction by \cite[Corollary~4.9(2) and (4.13)]{MSfield}.
Indeed the local conditions are preserved by restriction and
conjugation by functoriality of Kummer maps, and our polarization
is defined over $\Q$. Consequently corestriction on the reduced
groups is surjective. By duality $C_F/\ell C_F$ is dual to
$C_F[\ell]$, so $(\sigma-1)^2 C_F\subseteq\ell C_F$.

\emph{The norm.}
Let $\sigma$ generate $\Gal(F/E)$, put $u=\sigma-1$, $m=\ell^b$
and suppose $b>0$. On $C=C_F$ the norm is
\[
 N=\sum_{i=0}^{m-1}\sigma^i
     =\sum_{k=0}^{m-1}\binom m{k+1}u^k .
\]
Since $u^k C\subseteq \ell^{\lfloor k/2\rfloor}C$ and
$v_\ell\binom m{k+1}\ge b-v_\ell(k+1)$, every term for $k\ge2$
has image in $\ell^{b+1}C$. Indeed
$\lfloor k/2\rfloor>v_\ell(k+1)$ for $\ell\ge5$ and $k\ge2$.
Therefore
\[
    N\equiv \ell^b\big(1+\tfrac{m-1}{2}u\big)
              \pmod{\Hom(C,\ell^{b+1}C)} .
\]
The parenthesized endomorphism is invertible modulo $\ell$ and
hence on $C$. We obtain $NC+\ell^{b+1}C=\ell^b C$, so
$NC=\ell^b C$ by Nakayama. Since $uN=0$, this already implies $\ell^b u C=0$.
In fact $N=\ell^b\id_C$. For each $k\ge1$ we have
$u^k C\subseteq\ell^{\lfloor(k-1)/2\rfloor}u C$, and
$\lfloor(k-1)/2\rfloor\ge v_\ell(k+1)$ for $\ell\ge5$.
Thus all terms with $k\ge1$ vanish on $C$.
As $N=\res_{F/E}\operatorname{cor}_{F/E}$, surjectivity of
corestriction and injectivity of restriction give
\eqref{primarytransfer}.

\emph{Elementary divisors.}
Take $E=\Q$ and $b=j$. The equality $\ell^j C_F\simeq C_\Q$
determines every cyclic summand of $C_F$ of length greater than
$j$. Let $F_1$ be the degree-$\ell$ subfield. The group
$\ell^{j-1}C_F\simeq C_{F_1}$ has the same $\ell$-rank as $C_F$
by \eqref{primaryrank}. Hence no cyclic summand has length less
than $j$, and precisely $h$ have length $j$. This proves
\eqref{primaryformula}.
\end{proof}

\begin{rem}
Suppose $A=\prod_i\Res_{K_i/\Q} A_i$ and $L$ is linearly
disjoint from the compositum of the $K_i$.
The elementary divisor formula also applies separately to each
original factor $A_i/K_i$ over $K_iF$. In that formula use the
reduced group over $K_i$ and replace $h$ by
$\dim_{\f} e_i' U$, where $e_i'$ is the idempotent of the
product $A$ projecting onto $\Res_{K_i/\Q} A_i$. Indeed the
Selmer groups split under these idempotents and Shapiro identifies
the factors with the indicated Selmer groups, including their
Kummer conditions. This follows from $K_i\otimes_\Q F=K_iF$,
the corresponding product decomposition over completions, and
compatibility of the Kummer maps with restriction of scalars.
Thus both \eqref{primaryrank} and the restriction identity in
\eqref{primarytransfer} pass to the summands.
\end{rem}

\begin{cor}
Under the hypotheses of Theorem~\ref{growth}, write
$F_i$ for the layer of degree $\ell^i$. For $1\le n\le i<j\le a$,
restriction from $F_i$ to $F_j$ induces isomorphisms on
$\Sel_{\ell^n}$ and $\sha[\ell^n]$. At level $n=1$
corestriction between any two distinct layers, including
to the ground field, vanishes on both groups.
\end{cor}
\begin{proof}
Restriction on cohomology is injective by the absence of
invariants over $L$. The point groups agree, so this is
also true on the Kummer quotients. For $n\le i$ the $\ell^n$-torsion
in the two reduced groups has the same order $\ell^{n(d+h)}$
by \eqref{primaryformula}. The divisible parts agree, so the
orders of the $\ell^n$-torsion in the two full primary groups
also agree. Now apply the Kummer sequences. At level $n=1$,
corestriction followed by restriction
is the group norm. It is zero since the norm for a cyclic
group of order $d>1$ a power of $\ell$ equals
$(\sigma'-1)^{d-1}$ in the modular group algebra for a
generator $\sigma'$, and the action has blocks of length
at most two.
\end{proof}

\section{Frobenius prescriptions}\label{sec:frob}

We need two kinds of control by Chebotarev. First we prescribe
a symmetric form at one prime. Then, keeping that form zero
at a new prime, we prescribe its mixed pairings with an
arbitrary finite collection of earlier prime directions.
All prescriptions use one common Frobenius at the new prime.

\subsection{Reading a form locally}
For $W,E$ as in Section~\ref{sec:forms} take finitely many
Selmer cocycles. The cochains in \eqref{primitive} can be
chosen unramified outside $B$ and the ramification of $W$.
Here unramified means inflated from the unramified quotient.
Indeed all our continuous cochains factor through finite
quotients. At an extra prime $p$ the input cocycles are
unramified since inertia acts trivially and their classes
are unramified. The differential of $H$ is therefore
unramified. Its restriction to inertia shows that $H$ on
inertia is a homomorphism to $\f(1)$. It is tame and is a
multiple of the restriction of the global Kummer cocycle of
$p$. Subtract that multiple, introducing no other
ramification outside $\ell$. Now $H$ factors locally through
the unramified quotient by its differential equation. The
same adjustment works in any fixed space of forms tensored
with $\f(1)$ by using coordinates in a basis.

If $\beta$ is ramified only at primes where $W$ and the
chosen cochains are unramified, and is split at $B$ and the
ramification of $W$, formula \eqref{ct} only receives
contributions at the conductor of $\beta$. At each such
prime $q$ suppose $F_q-1$ is invertible on $W$, where $F_q$
is arithmetic Frobenius. Normalize $x,y$ to zero locally
by coboundaries. If $x$ changes by $dv$ add $E(v\cup y)$
to $H$, and if $y$ then changes by $dw$ subtract
$E(x_{\rm new}\cup w)$. The invariant in \eqref{ct} is
unchanged. In the first step $u_q$ changes by $\beta\cup v$
and the terms cancel. The second changes the local expression
by $dE(u_q\cup w)$ with $u_q$ the current cochain.
After normalization we may use the zero local lift.
The local contribution is the pairing of the ramified
character with the normalized unramified $H$, hence a
nonzero scalar times $H(F_q)$ after choosing a generator
of $\f(1)$. Indeed unramified lines pair trivially, both
local spaces have dimension two and local duality is perfect.
The same calculation holds for a sum of characters, with
the contribution depending only on their inertia at $q$.

\subsection{Simultaneous primitives}
We describe a convenient linear choice in
\eqref{primitive}. Use the symmetry sign $\eta$ as above. Suppose a finite $\cD$-module $M$
indexes a $\cD$-linear family of cocycles $x_m$ in $W$.
Assume $E$ is balanced and all pairwise cups are locally
zero in cohomology. Let $X(g)$ be the map $m\mapsto x_m(g)$.
On maps $f,g$ put
\[
  \kappa(f,g)(m,n)=E(fm,gn)-\eta E(fn,gm).
\]
This is alternating in the maps. Its values are balanced
forms on $M$ of symmetry $-\eta$. Let $h$ be a
one-cochain with values in this space tensored with
$\f(1)$, satisfying
\begin{equation}\label{heis}
 dh(g,g')=-\tfrac12\kappa(X(g),gX(g')) .
\end{equation}
Such $h$ exists since the right side is a cocycle with
trivial class in each matrix entry and the space of forms
is a direct summand as a Galois module. The action on
entries is only cyclotomic. An ordinary primitive for
the ordered pair $x_m,x_n$ is
\begin{equation}\label{ordered}
     -h(g)(m,n)-\tfrac12 E(x_m(g),x_n(g)).
\end{equation}
This follows by differentiating the last term with the
cochain differential. We may compute \eqref{heis} as
a lifted group action. The law in the translation group is
\[
     (f,h)(g,k)=(f+g,h+k+\tfrac12\kappa(f,g)).
\]
The map with components $X,h$ is a cocycle for this law,
equivalently a homomorphism into the semidirect product
with the linear action. Its commutators over the kernel
of that linear action give $\kappa(f,g)$.

Here and below cocycle representatives are taken unramified
outside $B$ and the ramification of the coefficient module.
In particular we may impose the same condition on $h$
by the Kummer adjustment above.

At a chosen unramified Frobenius with no fixed vector
on $W$, conjugate by a translation to make its first
coordinate zero. This implements the simultaneous
coboundary changes above. More explicitly, replacing
$X(g)$ by $X(g)+g u-u$ by conjugation also replaces
$h(g)$ by
\[
 h(g)+\tfrac12\big(-\kappa(u,X(g))+
                   \kappa(X(g)-u,g u)\big).
\]
Writing $H$ for \eqref{ordered}, $X'=X+g u-u$ at $g$,
and $u_m=u(m)$, expansion gives
\[
 H'_{mn}(g)-H_{mn}(g)=E(u_m,X_n(g))-E(X'_m(g),g u_n)
                             +\tfrac12(g-1)E(u_m,u_n).
\]
The first two terms are the ordered coboundary correction. In particular the evaluations
agree at a Frobenius of multiplier one. The conjugation does not introduce any
ramification outside that of the fixed cochains and
modules. We call the resulting value of $h(F_q)$
the normalized form. A central translation at such a
Frobenius adds its value to the normalized form, since
the change in the first coordinate is independent of
the central coordinate. Here and throughout, specializations
by Chebotarev permit a choice of a place over $q$
realizing the chosen element, and one generator of
$\f(1)$ is used in reading the form.

\section{Choosing the first conductor}

Choose a $\cD$-linear section of Selmer classes into
cocycles, possible by semisimplicity. Write the selected
cocycles as $x_s$, $s\in S$. At good primes away from
$\ell$ they are unramified, since inertia acts trivially
on the module and the classes are unramified. Local Tate
duality makes the Kummer images isotropic for the
polarized pairing. Use \eqref{heis} with $M=S$, $W=V$,
$E=e$ to obtain a cochain $h_0$ with values in balanced
symmetric forms, unramified outside $B$. Denote the map of first coordinates
by $X$ and put $T_0=\Hom_{\cD}(S,V)$.

\begin{lem}\label{translations}
If $N=\ker(G\to\Gamma)$ then $X(N)=T_0$. The equality
continues to hold on the intersection with the kernel
of any finite abelian quotient of $G$.
\end{lem}
\begin{proof}
On $N$ this map is additive and its image is a
$\Gamma$-submodule. The module $T_0$ is a summand
of a sum of copies of $V$ since $S$ is a summand of a
free $\cD$-module. Every $\Gamma$-map $T_0\to V$
is evaluation at an element of $S$, first for the free
module by the commutant assertion and then for the
summand by extension. A proper image would yield a
nonzero such evaluation vanishing on $N$. The corresponding
class inflates from $H^1(\Gamma,V)=0$, since a central
nonidentity scalar acts trivially on group cohomology
and its difference with one is invertible on $V$.
This contradicts the definition of $S$. Finally for
a lift $z$ of such a scalar the commutators $[z,n]$,
$n\in N$, still give all translations, since their
images are $(z-1)X(n)$.
\end{proof}

\begin{lem}\label{choose}
Fix $a\ge1$ and a finite set $B'$ containing $B$ and
all ramification of the cochains chosen so far. One
can realize any balanced symmetric form on $S$ as the
normalized form of $h_0$ at a good prime $q\notin B'$.
The prime can be taken arbitrarily large with
$q\equiv1\bmod\ell^a$, Frobenius acting by $w$ on $V$,
and every rational prime of $B'$ an $\ell^a$-th power
modulo $q$. One may also require splitting in a fixed
abelian $\ell$-extension of $\Q$.
\end{lem}
\begin{proof}
Work in a common finite Galois quotient containing the
cochain data, the indicated abelian extension and
\[
      \Q\big(\mu_{\ell^a},p^{1/\ell^a}:
                          p\in B',\ p<\infty\big).
\]
The last field is abelian over the cyclotomic field
$\Q(\mu_{\ell^a})$ and has $\ell$-power degree over
$\Q(\mu_\ell)$. Lift $w$ arbitrarily, then raise the
lift to a power congruent to one modulo the order of $w$
and divisible by a sufficiently large power of $\ell$.
This fixes the two auxiliary fields because the original
lift fixes $\mu_\ell$. By Lemma~\ref{translations}
one can take commutators of arbitrary first translations
over $\Gamma$-identity, with both lifts fixing
$\mu_{\ell^a}$. Their commutator fixes the two auxiliary
fields and has only the central translation
$\kappa(f,g)$ on the cochains. Products of these realize
all desired changes by Lemma~\ref{span}. The first
coordinates of the chosen Frobenius do not change.
Apply Chebotarev to the modified element.
\end{proof}

\subsection{Joint prescription of mixed forms}
Call a surjection $\widetilde\lambda:G\to\Z/\ell^a\Z$
of prime conductor $p$ a prime direction if $p$ is admissible
and the character splits at $B$. Write $\lambda$ for its
reduction. Lemma~\ref{choose} and the local computation show
that for every symmetric form there is a positive-density
Chebotarev set of primes giving prime directions with that
form as $P_\lambda$. Indeed choose a generator of the
character group of order $\ell^a$ and scale it by a unit
to absorb the nonzero local scalar. The zero form needs
no scaling.

\begin{lem}\label{joint}
Fix prime directions $\widetilde\lambda_i$ at distinct
primes $p_i$ for $1\le i\le m$, with no condition on
their values at one another's conductors. Put $I_i=U_{\lambda_i}$.
For any $c_i\in\AltD(I_i)$ there is a positive-density
Chebotarev set of primes $q$ giving a prime direction
$\widetilde\mu$ with
\begin{equation}\label{prescription}
 P_\mu=0,\qquad C_{I_i}(\lambda_i,\mu)=c_i\quad(1\le i\le m).
\end{equation}
We can take $q$ split in every $\widetilde\lambda_i$ and
$\widetilde\mu$ split at each $p_i$.
\end{lem}
\begin{proof}
Choose $\cD$-linear lifts of $s\in I_i$ to Selmer cocycles
$x_s+\eps u_{i,s}$ in $M_{\lambda_i}$ with the fixed constant
representatives. This is possible by Lemma~\ref{first},
lifting coboundaries and semisimplicity of $\cD$.
Use \eqref{heis} with $E_{\lambda_i}$ to obtain central
cochains $h_i$ in balanced alternating forms on $I_i$.
Choose them unramified outside $B\cup\{p_i\}$ as above.

Put $T_i=\Hom_{\cD}(I_i,V)$. The joint translation
coordinates lie in $T_0\oplus\bigoplus_i T_i$, with
$T_0=\Hom_{\cD}(S,V)$. The action associated to $g\in G$
is, with $\gamma=g|_V$,
\[
 (f,(w_i)_i)\longmapsto
 \big(\gamma f,(\gamma w_i+\lambda_i(g)\gamma f|_{I_i})_i\big).
\]
All the central laws can be used at once: apply the
alternating map for $h_0$ to the bottom coordinates and
the map for $h_i$ to $f|_{I_i}+\eps w_i$ in the $i$th
module. The scalar action on every center is cyclotomic.

Over the common kernel of the residual representation,
the $\widetilde\lambda_i$ and the action on $\mu_{\ell^a}$,
the translation image projects onto $T_0$ by
Lemma~\ref{translations}. This image, ignoring the centers,
is a vector space. Conjugate by inertia at $p_i$ mapping to
$1$ under $\lambda_i$ and subtract the initial vector.
This gives the pure $i$th upper coordinate $f|_{I_i}$:
inertia acts trivially on $V$ and all other characters.
Any map on $I_i$ extends to $S$. Hence the image is the
entire direct sum.

As in Lemma~\ref{choose}, take an initial Frobenius above $w$
fixing the character fields and the Kummer field for
$B\cup\{p_1,\ldots,p_m\}$. Commuting pure bottom translations
gives all changes to $h_0$ and does not affect any $h_i$,
since the bottom copy is isotropic for \eqref{pair2}.
Commuting a pure $i$th upper translation $v$ with a pure
bottom translation $f$ changes only $h_i$, by
\[
       (s,t)\longmapsto e(vs,ft)-e(vt,fs).
\]
These span $\AltD(I_i)$ by Lemma~\ref{span}. The commutators
preserve the auxiliary fields exactly as before. At the
candidate Frobenius all $\lambda_i$ vanish, so the first
coordinates can be normalized simultaneously. After
normalization the ordered primitives are the negatives
of the central values. Applying \eqref{ct} gives
\eqref{prescription}, since the local scalar is common to
all entries and can be absorbed into $\widetilde\mu$.
\end{proof}

\section{Distribution by conductor}\label{sec:distribution}

We now prove the counting and distribution assertions of
Theorem~\ref{law}. All limits in this section have
$A,\ell,a,B$ fixed. In particular, ranks of spaces and the
degrees of finite Galois extensions used to prescribe any
fixed number of directions can depend on these data.

\subsection{The random support}
For an admissible $q$ put
\[
  b_q=\min(a,v_\ell(q-1)),\qquad
  D_q=\Hom(\F_q^\times,\Z/\ell^a\Z),\qquad
  w(q)=|D_q|-1=\ell^{b_q}-1.
\]
Extend $w$ to a multiplicative function supported on
squarefree integers with admissible prime factors, zero
on all other integers. For each support $R$ with product
at most $X$ choose a nonzero local character in $D_q$ for
each $q\in R$. Initially we count all tuples, without
imposing splitting at $B$ or surjectivity. By
Kronecker--Weber this counts each global character with
these ramification constraints exactly once. The weight
of the support is the product of the $w(q)$, and given
the support the choices are independent and uniform on
$D_q\setminus\{0\}$.

\begin{lem}\label{support}
For some $c_0>0$,
\[
              \sum_{n\le X} w(n)
                \sim c_0 X(\log X)^{a\theta_\ell-1}.
\]
For any fixed finite list of admissible primes, their
membership indicators in $R$ converge jointly to independent
Bernoulli variables of parameters $w(q)/(q+w(q))$.
\end{lem}
\begin{proof}
The proof of Lemma~\ref{image} puts all scalar principal
units in the $\ell$-adic image once $\ell\nmid b$, since
raising to the $b$th power is an automorphism on these
units. Their multipliers cover all principal units and
they act trivially on $V$. Hence
$\Q(V)\cap\Q(\mu_{\ell^a})=\Q(\mu_\ell)$.
For $1\le j\le a$ the primes congruent to one modulo
$\ell^j$ with fixed-point-free action on $V$ have density
$\theta_\ell/\varphi(\ell^j)$ by Chebotarev. Summing with
weights $\varphi(\ell^j)$ gives the prime mean
$a\theta_\ell>0$ of $w$ by Lemma~\ref{image}.

This is a nonnegative frobenian multiplicative function:
its values on primes outside a finite set depend on
Frobenius in a fixed finite extension, its prime-power
values are bounded, and $w(n)\ll_\epsilon n^\epsilon$
for each $\epsilon>0$. Apply \cite[Lemma~2.8]{LM}.
Deleting finitely many Euler factors multiplies the leading
constant by $\prod_q(1+w(q)/q)^{-1}$ over the deleted primes.
This gives the joint absence probabilities, and inclusion
and exclusion proves the claim.
\end{proof}

We will use the following consequence of Lemma~\ref{support}.
An event witnessed by finitely many included primes, with
countably many possible witnesses, has probability tending
to one if it holds almost surely for the infinite product
of the Bernoulli laws. Indeed a finite union of witnesses
has limiting probability arbitrarily close to one. In the
product model every positive-density Chebotarev set of
admissible primes occurs infinitely often, since its sum
of inclusion probabilities diverges. This remains true
simultaneously for any countable collection of such sets.
Thus one can first choose a finite tuple and then use
Chebotarev sets depending on that tuple. No uniform prime
estimate for these varying tuples is required here.

\subsection{Splitting and the first form}
Write $J=\prod_{p\in B,\ p<\infty}\Z/\ell^a\Z$.
Let $j_q:D_q\to J$ evaluate the prime character on the
primes of $B$, and put $J_0=\sum_q j_q(D_q)$. With arithmetic
Frobenius conventions these are evaluations on residue
classes of the primes. The splitting condition is
$\sum_q j_q=0$, infinity splits automatically.

Choose the simultaneous primitive for $S$ unramified outside
$B$ as in Section~\ref{sec:frob}. For each admissible $q$
we get a homomorphism
\[
     p_q:D_q\to\SymD(S)
\]
by pairing the reduction of the local character with the
normalized primitive, entry by entry. It is defined also
for characters which do not split individually at $B$:
only the inertia restriction is used. When the global
tuple splits at $B$ the sum $\sum_q p_q$ is exactly
$P_\chi$ by \eqref{ct}. This distinction allows splitting
to arise by cancellation.

\begin{lem}\label{equid}
In the initial tuple count the joint sums of $j_q,p_q$
are asymptotically uniform on $J_0\times\SymD(S)$.
The probability of failure of surjectivity tends to zero.
\end{lem}
\begin{proof}
Fix a nontrivial complex character of the indicated finite
group. If it is nontrivial on the second factor, it is
nontrivial on the joint local image at every prime of some
positive-density Chebotarev set by Lemma~\ref{choose}
with individual splitting at $B$. If it depends only on
$J_0$, it is nontrivial on $j_q(D_q)$ for at least one $q$,
and thus on a positive-density set. Indeed, writing the
character of $J_0$ as the restriction of a character of $J$,
with exponents $m_p$, triviality on $D_q$ is equivalent to
$\prod_{p\in B,\ p<\infty}p^{m_p}$ being an
$\ell^{b_q}$-th power modulo $q$. The integer $b_q$ and
this test are Frobenius conditions in a fixed cyclotomic
and Kummer extension unramified outside $B$, to which we
adjoin $\Q(V)$. This argument works also when $J_0$ is proper.

A nontrivial character of $D_q$ has average $-1/w(q)$ on
its nonzero elements. Given the support, the Fourier
coefficient is therefore at most $(\ell-1)^{-N}$ in
absolute value if $N$ of the specified primes occur.
For every fixed lower bound on $N$ this happens with
probability tending to one. Fourier inversion proves the
first assertion. There is a positive-density set of
admissible primes with $b_q=a$. At each included prime in
this set the chance that the local order is smaller than
$\ell^a$ is $(\ell^{a-1}-1)/(\ell^a-1)$. Independence
proves the second assertion.
\end{proof}

In particular the field count in Theorem~\ref{law} follows
with $c_{A,\ell,a,B}=c_0/(|J_0|\varphi(\ell^a))$.
Each field contributes $\varphi(\ell^a)$ markings.
Every prescribed value of the first form together with
splitting has limiting probability
$1/(|J_0||\SymD(S)|)>0$ in the original count.

\subsection{Conditional distribution on the radical}
Fix $b\in\SymD(S)$ and let $I=\rad b$. We may suppose
$\AltD(I)\ne0$. Fix a nonzero linear functional
$f:\AltD(I)\to\f$ and a nontrivial additive character
$\psi$ of $\f$.

\begin{lem}\label{array}
For each fixed $n\ge1$, with probability tending to one
the support contains $2n$ distinct primes with prime
directions $\widetilde\lambda_1,\ldots,\widetilde\lambda_n$,
$\widetilde\mu_1,\ldots,\widetilde\mu_n$ such that all
their first forms vanish and
\[
          M=\big(f(C_I(\lambda_i,\mu_j))\big)_{1\le i,j\le n}
                  \ \text{is invertible}.
\]
These directions can be selected as a function of the
support alone, before sampling the nonzero local characters.
\end{lem}
\begin{proof}
First use Lemma~\ref{choose} to obtain $n$ primes giving
zero first form on all of $S$. For these directions
$I_i=S$ in Lemma~\ref{joint}. Choose an alternating balanced
form on $I$ with $f$-value one and extend it to $S$ by
a $\cD$-linear retraction onto $I$. For column $j$ prescribe
this extension in position $j$ and zero elsewhere.
Lemma~\ref{joint} gives a positive-density Chebotarev set
for each column, with splitting at $B$ and full local order.
Choosing distinct primes yields the identity matrix.
The finite-witness argument following Lemma~\ref{support}
applies to these successive choices. One may select the
first witness in a fixed enumeration.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{law}]
Condition on splitting and on $\sum p_q=b$, postponing
the surjectivity condition. By Lemma~\ref{equid} these
conditions have positive limiting probability, so
Lemma~\ref{array} still holds with probability tending
to one. Fix a support with a witness and all the choices
outside it. Each of the displayed directions contributes
zero to both conditioning sums. Its coefficient is thus
still uniform among the nonzero elements of $\Z/\ell^a\Z$,
independently for the $2n$ primes. Its reduction has law
\[
   \pi(0)=\frac{\ell^{a-1}-1}{\ell^a-1},\qquad
   \pi(t)=\frac{\ell^{a-1}}{\ell^a-1}\quad(t\ne0),\qquad
   \|\pi\|_2^2\le\|\pi\|_\infty\le\frac1{\ell-1}.
\]
The outside choice itself splits at $B$ and has first
form $b$. Its reduction and all the displayed directions
therefore belong to $\cX_I$. For the reduced coefficient
vectors $x,y\in\f^n$, Proposition~\ref{polar} gives
\[
                 f(Q_\chi)=u(x)+v(y)+x^{\rm t}My
\]
for two functions $u,v$ which absorb the remaining terms.
The matrix $(\psi(x^{\rm t}My))_{x,y\in\f^n}$ has operator
norm $\ell^{n/2}$ by orthogonality. The two additional
phases preserve Euclidean norms. Hence the absolute value
of the conditional Fourier coefficient is at most
\[
        \ell^{n/2}\|\pi^{\otimes n}\|_2^2
                \le\left(\frac{\sqrt\ell}{\ell-1}\right)^n .
\]
First let $X$ tend to infinity, and then $n$ to infinity.
Fourier inversion gives the conditional uniform law.
Removing nonsurjective tuples changes the limit by zero.
Together with Proposition~\ref{shapiro} this proves
\eqref{jointlaw} and \eqref{blocks}.
\end{proof}

\subsection{How often the second radical is zero}
\begin{proof}[Proof of Theorem~\ref{strata}]
Theorems~\ref{growth} and~\ref{primary} give the arithmetic
assertions. The probability formula is immediate from
Theorem~\ref{law}. We bound it uniformly in $\dim S$.
Call a first radical minimal when it has the simple
multiplicities constructed in Lemma~\ref{balance}.
Here are the uniform finite-field estimates. Decompose into
orbits of simple types under duality. For a pair of distinct
dual types the form is a square matrix over a finite field of
order $Q\ge\ell$, with the transpose forced on the opposite
block. Its singular probability is at most $1/(Q-1)$,
by counting kernel lines. For a self-dual type $D_0$ of
multiplicity $n>0$ write $Q=|\End_{\cD}D_0|$.
A diagonal block has $H$ possible balanced symmetric forms.
Off the diagonal one may pick an arbitrary balanced pairing,
giving $Q$ choices for each unordered pair. These choices
are independent in the uniform distribution. The probability
that a specified simple submodule is in the radical is
$H^{-1}Q^{1-n}$, by putting it first in a decomposition.
Thus the expected number of such submodules is at most
$Q/(H(Q-1))$. If $H>1$ this is at most $1/(\ell-1)$ since $H\ge\ell$.

If $H=1$, identify the simple with its dual by a balanced
alternating form. Every balanced pairing on it is then
alternating by taking the symmetric part. Consequently all
endomorphisms in the finite field are self-adjoint for this
form. The matrix on multiplicities is alternating over that
field. Its nullity has the parity of $n$. If the minimum
nullity is missed, the radical contains at least $Q+1$
simple submodules. The same expectation bound divided by
$Q+1$ is at most $1/(Q-1)$. A union bound over the types
gives failure probability at most $d_A/(\ell-1)$.
On a minimal radical every simple summand is self-dual
and occurs only once. Different summands are orthogonal
for every balanced form. On each summand the alternating
forms constitute a nonzero vector space and every nonzero
member is perfect. Thus the probability that the second
form is singular, conditional on any first form with
minimal radical, is at most $d_A/\ell$. This proves the
stated estimate.
\end{proof}

\section{Counting first conductors}

There is a uniform estimate even when one has no bound on
the dimension of $S$ as $\ell$ varies. The reference set of
primes in this estimate includes splitting conditions.

\begin{thm}\label{count}
For the product $A$ of the restrictions of scalars in
Theorem~\ref{main}, include $\Sigma$ in $B$ and the primes
ramified in the normal closure of $DK_1\cdots K_t$ in $B'$.
Fix the data of Lemma~\ref{choose}, before prescribing the
form. Among primes $q\equiv1\bmod\ell^a$ outside $B'$,
with Frobenius fixed-point-free on $V$, splitting in the
auxiliary abelian $\ell$-extension and with every finite
prime of $B'$ an $\ell^a$-th power modulo $q$, a subset of
relative natural density at least
\[
                  1-\frac{\dim_\Q\End^0_\Q A}{\ell-1}
\]
can serve as the first conductor in Theorems~\ref{main}
and~\ref{growth} by the construction below. If the minimum radical $U$ is zero,
one conductor suffices on this subset. In general for
each such first conductor a positive-density set of
second conductors suffices.
\end{thm}
\begin{proof}
The reference set has positive density by Lemma~\ref{choose}.
In its defining finite quotient, enlarged to include the
cochains, the central translations constructed there fix
the reference conditions and act transitively by addition
on the normalized forms. Thus on uniformly counted elements
the distribution is uniform on the full space of balanced
symmetric forms. The isomorphism type of the radical is
conjugacy invariant. Indeed, once the translation coordinate
is zero, conjugation by a linear element scales the form
by the multiplier. Conjugation by a translation disappears
upon renormalizing, since the first coordinate can be
killed uniquely and the multiplier is one. Chebotarev
therefore converts invariant probabilities to relative
densities. The first probability estimate in the proof
of Theorem~\ref{strata} gives the stated lower bound
for minimal radicals. For each minimum radical use Lemma~\ref{joint} and the
two-prime argument in Section~\ref{sec:sparse}. If the radical
is zero, $Q_\chi$ is already nonsingular on the zero space.
\end{proof}

\begin{cor}\label{oneram}
For sufficiently large $\ell$ with $\sha(A/\Q)[\ell]=0$
one can use just one prime and obtain
$\sha(A/F)[\ell]=0$ at every layer. The same one-prime
point stability holds, without the hypothesis on $\sha$,
if every self-dual simple $\cD$-module admits a perfect
balanced symmetric form. This includes products over
$\Q$ of pairwise nonisogenous simple varieties with
endomorphism algebra $\Q$, with arbitrary multiplicities.
\end{cor}
\begin{proof}
In the first case $S=A(\Q)/\ell A(\Q)$ by Kummer theory.
On the rational Mordell--Weil space the canonical height
pairing is a nondegenerate real symmetric solution of the
balance equations for the Rosati involution. These are
rational linear equations, so approximation gives a
nondegenerate rational solution, fixed before varying
$\ell$. Clear denominators and exclude primes dividing its
determinant or the torsion order. Reduction gives a
nondegenerate balanced symmetric form on $S$, hence the
minimum radical is zero. Apply Theorems~\ref{growth}
and~\ref{count}. In the second case Lemma~\ref{balance}
already gives zero radical. For the example use a product
polarization so that the involutions on matrix blocks are
transposes.
\end{proof}

\section{A fixed number of ramified primes}\label{sec:sparse}

For an arbitrary endomorphism algebra we use the minimum
radical $U$ constructed in Lemma~\ref{balance}. There is
another useful choice in the elliptic case.

\begin{cor}\label{twonew}
Let $E_1,\ldots,E_t$ be pairwise nonisogenous elliptic curves
over $\Q$, each of rank at least two. For every sufficiently
large prime $\ell$, every $a\ge1$ and each fixed $r\ge2$,
a positive lower proportion of all tame cyclic fields of
degree $\ell^a$ with exactly $r$ ramified primes preserve
all the point groups and give \eqref{introformula}
with $h=2$ for each curve separately in every nontrivial
layer. One may impose the finite splitting and disjointness
conditions of Theorem~\ref{main}.
\end{cor}

\begin{proof}[Proof of Theorem~\ref{main} and Corollary~\ref{twonew}]
Take $B$ to contain $\Sigma$ as well as the required primes,
and exclude conductors divisible by primes ramified in the
normal closure of $DK_1\cdots K_t$. In the general case
take $b\in\SymD(S)$ as in Lemma~\ref{balance}, with radical
$U$, and choose a nonsingular $c\in\AltD(U)$.
For the corollary take $A=\prod_i E_i$ with its product
polarization. Then $\cD=\f^t$ and
$S=\bigoplus_i\Sel_\ell(E_i/\Q)$. Each summand has
dimension at least two by Kummer theory. Choose $b$ with
radical a plane in each summand, and $c$ alternating
and nonsingular on each plane. This prescription for $U$
is independent of any assumption on $\sha$.

\smallskip\noindent
\emph{Choosing the primes.}
Take $q_1$ in a fixed positive-density Chebotarev set
giving a prime direction $\widetilde\lambda$ with
$P_\lambda=b$. For this choice apply Lemma~\ref{joint}
with $m=1$ to get a prime $q_2$ and a prime direction
$\widetilde\mu_2$ with $P_{\mu_2}=0$ and
$C_U(\lambda,\mu_2)=c$. Choose $q_3,\ldots,q_r$
distinct and different from the first two, using the
same lemma with mixed value zero. These choices all use
the data at $q_1$ alone. They need not split at one another.
Put $\widetilde\mu=\sum_{i=2}^r\widetilde\mu_i$.
For $\chi_t=\lambda+t\mu$, $t\in\f$, we have
\[
        P_{\chi_t}=b,\qquad
        Q_{\chi_t}=Q_{\lambda,U}+t c+t^2 Q_{\mu,U}.
\]
In the general case, any nonzero radical of the latter
form must contain one of the specified simple summands
of $U$, since these are pairwise nonisomorphic. Fix a
nonzero vector in each. Each can be in the radical for at
most two parameters, by testing against a vector giving a
nonzero linear coefficient. In the elliptic case the form
on each plane is alternating, so degeneracy means vanishing
on the whole plane. Again there are at most two bad parameters
per plane. For $\ell>2d_A+1$ choose a single nonzero $t$
avoiding them all. Then $\widetilde\lambda+\tilde t
\widetilde\mu$ for any unit lift of $t$ has full inertia
at all $r$ primes. Theorems~\ref{growth} and~\ref{primary}
give the assertions at every layer. Every nontrivial subfield
ramifies at each conductor prime, proving disjointness.
Repeating with the auxiliary field enlarged proves the
successive disjointness assertion.

\smallskip\noindent
\emph{Uniformity in the first prime.}
Successive positive densities alone would not give the
claimed order of growth. The fields used at the second
step have a useful uniformity property. The bottom
cochains are fixed. As explained in Section~\ref{sec:frob},
the central cochain for the chosen lifts in $M_\lambda$
can be taken unramified outside $B\cup\{q_1\}$, by
subtracting global Kummer cocycles. Make this choice
before choosing any of the other primes.

The finite Galois field $H$ for the second choice can thus
be taken of bounded degree, ramified only at the fixed
places and $q_1$, with
\[
  M_0=\Q(V,\mu_{\ell^a})\subset H,\qquad
  [H:M_0]\text{ a power of }\ell,\qquad
  \log|\disc H|\ll 1+\log q_1 .
\]
Indeed over $M_0$ the linear shear, the two translation
groups with their central coordinates, the first character
and the auxiliary Kummer extensions are all of $\ell$-power
order. Their dimensions are bounded in terms of the fixed
data, including $\dim S$. The discriminant bound follows
from the local different bound $v(\mathfrak D)\le
e-1+e\,v_p(e)$ in normalized extension valuation for
ramification index $e$. The prescribed field $D$ need
not be included in $H$: we simply exclude its ramified
primes and those of the other fixed fields.

\smallskip\noindent
\emph{Uniform prime counting.}
Any exceptional real simple zero near one of $\zeta_H$
must come from $\zeta_{M_0}$. To see this, refine the
$\ell$-group extension into a tower of cyclic extensions
of degree $\ell$. In each layer the quotient of zeta
functions is a product of entire Hecke $L$-functions of
nontrivial characters. As $\ell$ is odd they pair with
distinct conjugates, and the order of the quotient at a
real zero is even. The fixed zeta function has a zero-free
real interval just to the left of one. The effective
Chebotarev theorem in the form recalled in \cite[(1.2)]{TZ}
therefore supplies $\gg Y/\log Y$ primes in $(Y/2,Y]$
in any one specified nonempty conjugacy class, uniformly
when
\[
 q_1\le \exp((\log X)^{1/5}),\qquad
         \log Y\ge \tfrac12(\log X)^{2/3}
\]
for sufficiently large $X$. In fact $(\log|\disc H|)^2=
O((\log X)^{2/5})$, the degrees are bounded and the
exceptional term is uniformly negligible. The constants
need not be effective here.

Choose $q_1$ up to this bound in a fixed positive-density
Chebotarev set from the first step. Its sum of reciprocals
is $\gg\log\log X$ by partial summation. For each $q_1$
choose $q_3,\ldots,q_r$ distinct in the prescribed second
set between $\exp((\log X)^{2/3})$ and
$\exp((\log X)^{4/5})$. The reciprocal sum for each
choice is again $\gg\log\log X$ uniformly, by summing the
dyadic estimate. Deleting a bounded number of earlier
choices has negligible effect. Put $d=q_1q_3\cdots q_r$.
Since $r$ is fixed, $d=X^{o(1)}$. The last choice $q_2$
in $(X/(2d),X/d]$ contributes $\gg X/(d\log X)$ primes.
All exclusions of bounded primes can be imposed from the
outset. The tuples therefore give the claimed lower bound,
since a field determines the conductor and at most $r!$
orders have been counted. The matching upper bound follows
from Landau's theorem on integers with $r$ prime factors:
tame conductors are squarefree and for each such conductor
there are at most $\ell^{ar}$ characters of order dividing
$\ell^a$, by the Chinese remainder theorem and cyclotomic
class field theory.
\end{proof}

\section{Consequences}

For curves of positive genus one may include the Jacobian.

\begin{cor}\label{curves}
In Theorem~\ref{main} the list may include smooth projective geometrically
connected curves of genus at least one.
\end{cor}
\begin{proof}
For each curve fix a finite extension of its base field over which it has a point,
embed by that point in its Jacobian over the enlarged field,
and apply the theorem there. A point over $K_iL$ is then
defined over the enlarged field as well. The two fields
intersect in $K_i$ by requiring disjointness also from the
normal closure of all enlarged fields.
\end{proof}

\begin{cor}\label{tower}
There is a totally real abelian extension $M/\Q$ of
infinite degree, with procyclic Galois group, such that
for every number field $K$ and every abelian variety $A/K$
the group $A(KM)$ is finitely generated. In particular
this holds for every abelian variety over every finite
extension of every intermediate field of $M/\Q$.
Over each such field a smooth projective curve of genus
at least two has only finitely many points.
One may require the extension to have the Northcott
property and any prescribed finite set of rational primes
to split completely.
\end{cor}
\begin{proof}
Enumerate the pairs $(K_i,A_i)$ and let $M_0=\Q$.
At stage $j$ apply the theorem to the first $j$ varieties
over $K_iM_{j-1}$, taking a fresh increasing odd prime
degree $\ell_j$ and compositing the resulting field
with $M_{j-1}$. Each group stabilizes from the stage at
which it is included. The finite stages are cyclic by
coprimality. For the last finite-generation assertion,
descend the variety to a number field contained in the
field of definition and include the finitely many
generators of the extension in a larger number field.
The point group is a subgroup of one of the groups just
proved finitely generated. For a curve admitting a point,
embed it in its Jacobian by that point. The curve, the
embedding and a finite set of generators of the Jacobian's
point group descend together to a number field. All the
points in question thus descend to that field, and the
finiteness theorem of Faltings \cite{Fal} applies.

To enforce the Northcott property, at stage $j$ exclude
all elements of absolute logarithmic height at most $j$
and degree at most $\ell_j[M_{j-1}:\Q]$ which are not
in $M_{j-1}$. This is a finite set by Northcott's theorem.
Include them and $M_{j-1}$ in the auxiliary normal field.
Disjointness then excludes every one of them from $M_j$.
Thus any bounded-height subset is contained in a finite
stage. One can impose the specified splitting at each step.
\end{proof}

\section*{Acknowledgment}
OpenAI's Codex and ChatGPT were used extensively in developing the
mathematical arguments, finding related work, checking
intermediate claims and preparing the text.

\end{document}